\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=28mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,citecolor=blue,urlcolor=blue,linkcolor=blue]{hyperref}
\hypersetup{pdftitle={Uniqueness of cocircular central configurations in a prescribed cyclic order},pdfauthor={Kefeng Liu and Yangshanshan Liu}}
\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}%
}{}
\makeatother
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\DeclareMathOperator{\tr}{tr}
\title[Cocircular central configurations in a prescribed order]{Uniqueness of cocircular central configurations in a prescribed cyclic order}
\author{Kefeng Liu}
\address[Kefeng Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{kefengliu@cqut.edu.cn}
\author{Yangshanshan Liu}
\address[Yangshanshan Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{lyss6133@126.com}
\date{\today}

\begin{document}
\begin{abstract}
For $N\ge3$ fixed positive masses there is at most one cocircular Newtonian central configuration in each prescribed cyclic order, up to direct similarity. The circumcentre need not coincide with the centre of mass. The same uniqueness holds for like-signed point vortices. With forces proportional to $r_{ij}^{-\rho}(q_j-q_i)$, uniqueness holds for positive pair coefficients when $\rho\ge3/2$ and for positive factored coefficients when $\rho\ge4/3$. The problem in lengths and half-angles is strictly convex for $\rho\ge2$. For smaller exponents in these ranges we use continuation and positivity of the Hessian at critical points. For coefficients $m_i m_j$ and $\rho\ge4/3$, existence is equivalent to $N-3$ real analytic equalities. At each solution on the unit circle the angular Hessian is positive definite after fixing one angle.
\end{abstract}
\maketitle

\section{Introduction}

Consider $N\ge3$ distinct points $q_i$ in the oriented Euclidean plane, with masses $m_i>0$. Write
\[
 M=\sum_i m_i,\qquad c=\frac1M\sum_i m_iq_i,\qquad
 I=\sum_i m_i|q_i-c|^2,\qquad r_{ij}=|q_i-q_j|.
\]

For positive symmetric coefficients $b_{ij}=b_{ji}$, the equations of motion and the corresponding central configuration equations are
\[
 m_i\ddot q_i=\sum_{j\ne i} b_{ij}r_{ij}^{-\rho}(q_j-q_i),
\]
\begin{equation}\label{cc}
 \sum_{j\ne i}b_{ij}r_{ij}^{-\rho}(q_i-q_j)=\lambda m_i(q_i-c)
 \qquad(1\le i\le N).
\end{equation}
Each solution of \eqref{cc} gives a rigid rotation about $c$ with angular speed $\sqrt{\lambda}$, where $\lambda>0$ is the common multiplier. For the usual coefficients $b_{ij}=m_i m_j$, the choice $\rho=3$ gives Newtonian central configurations. At $\rho=2$ a quarter turn gives the relative equilibrium equations for point vortices of one sign, with $m_i$ their absolute circulations and the common factor and sign absorbed into the angular velocity.

A configuration is \emph{cocircular} if the points lie on one circle. We call it \emph{centred} when the circumcentre equals $c$. Here the circumcentre is unrestricted. We fix a counterclockwise cyclic order of the labels and identify configurations by direct similarities, that is, translations, rotations and positive dilations.

\begin{theorem}\label{main}
Fix $N\ge3$, the positive masses, positive symmetric coefficients and the counterclockwise cyclic order. There is at most one cocircular solution of \eqref{cc} up to direct similarity if $\rho\ge3/2$. For $b_{ij}=b_i b_j$ with $b_i>0$ the conclusion holds for $\rho\ge4/3$.
\end{theorem}

For $b_{ij}=m_i m_j$ this includes Newtonian attraction and like-signed vortices. The number of labelled shapes is at most $(N-1)!$, or $(N-1)!/2$ if reflections are identified, since reversal pairs distinct cyclic orders. For $b_{ij}=m_i m_j$ with equal masses the regular polygon realizes every order, so both bounds are attained and the polygon is the only unlabelled shape.

\subsection{The role of the circumcentre}
Cors and Roberts~\cite[p.~365, remarks (4)--(5) after Corollary~4.7]{CR12} conjectured uniqueness at fixed order for the Newtonian four-body problem on a circle. Santoprete~\cite[Theorem~1]{San21} proved this using mutual distances and Ptolemy's relation. For four vortices, Gomez, Gutierrez, Little, Pelayo and Robert~\cite[Theorem~2.1 and Sections~3--4, 6--7]{GGLPR16} obtained a polynomial description of the cocircular locus and analysed its kite and isosceles trapezoid families. Our question fixes all strengths and their order, and allows arbitrary $N$.

For the usual coefficients and $\alpha=\rho-2\ge0$, Cors, Hall and Roberts~\cite[Lemma~3.1, Theorem~3.2 and Corollaries~3.3--3.4]{CHR14} established the unique angular minimum in each order after fixing rotation. Their reduction of the physical equations to angular stationarity assumes centring. For $\alpha>0$, Wang~\cite[Theorem~1]{Wan23} obtained the centred classification under the condition
\[
 N^{-1}\sum_{j=1}^{N-1}\csc^\alpha(j\pi/N)\le 1+\alpha/4 .
\]
Wu~\cite[Theorem~1.1]{Wu26} treats the centred problem for all $\alpha\ge0$, including the logarithmic endpoint. See also the Newtonian comparison in~\cite[Section~4]{LL27}. Without centring, even an equilateral triangle is central for arbitrary positive masses for the usual coefficients. A single angular minimum does not settle the radial equations for a free circumcentre.

We replace chords by determinants of vectors at half the original angles. Their lengths are independent variables. Varying both the lengths and the angles recovers all planar first variations, including the radial ones. Sections~\ref{sec:convex} and~\ref{sec:lift} prove uniqueness by strict convexity for $\rho\ge2$. Section~\ref{powers} uses positivity at critical points and continuation for the smaller exponents. This step uses the critical equations to control the length variations for factored coefficients.

\subsection{Realizability}
The unique critical frame need not represent a solution for the given data. Section~\ref{test} reduces existence to a positive definite binary form satisfying $N$ linear equations. For the usual coefficients a difference argument in Section~\ref{masslocus} proves positivity automatically. The remaining $N-3$ equalities cut out a proper real analytic mass locus for $N\ge4$. Section~\ref{near} proves angular rigidity and uniqueness for nearby prescribed lists of radii under a diameter bound.

\section{A convex problem in lengths and half-angles}\label{sec:convex}

Relabel the points in the prescribed order. Put $p=2-\rho$, and write
\[
 f_p(x)=
 \begin{cases}
 (1-x^p)/p,&p\ne0,\\
 -\log x,&p=0 .
 \end{cases}
 \qquad a_{ij}=b_{ij}(m_i m_j)^{-p/2}.
\]
The variables range over the open simplex product
\begin{equation}\label{domain}
 u_i>0,\qquad \sum_i u_i=2,\qquad
 0=t_1<t_2<\cdots<t_N<\pi .
\end{equation}
Associate to $(u,t)$ an $N$ by two matrix $Z$ with rows $Z_i=\sqrt{u_i}(\cos t_i,\sin t_i)$. For $i<j$ put
\[
 D_{ij}=\det\begin{pmatrix}Z_i\\Z_j\end{pmatrix}
       =\sqrt{u_i u_j}\sin(t_j-t_i)>0,\quad
 S=\sum_{i<j}D_{ij}^2=\det(Z^T Z).
\]
The last equality is Cauchy--Binet. Consider
\begin{equation}\label{objective}
              \Psi_p(u,t)=\sum_{i<j}a_{ij} f_p(D_{ij}).
\end{equation}
For Newtonian attraction with the usual coefficients this amounts to minimizing the explicit sum
\[
       \sum_{i<j}\frac{(m_i m_j)^{3/2}}
                   {\sqrt{u_i u_j}\,\sin(t_j-t_i)}.
\]
The variables $u_i$ are auxiliary. They will generally differ from the prescribed masses even at a physical solution.

\begin{lemma}\label{convex}
If $p\le0$, $\Psi_p$ has a positive definite Hessian on \eqref{domain} and has a unique critical point. This point is its minimum.
\end{lemma}
\begin{proof}
Put $\delta_{ij}=t_j-t_i$, $W_{ij}=a_{ij}D_{ij}^{p}$, with $W_{ji}=W_{ij}$ and $W_{ii}=0$, and $d_i=\sum_jW_{ij}$. Along a straight line in \eqref{domain} put $h_i=\dot u_i/(2u_i)$ and $v_i=\dot t_i$. Then
\[
 \ell_{ij}=(\log D_{ij})'
     =h_i+h_j+\cot\delta_{ij}(v_j-v_i),\qquad
 -(\log D_{ij})''=2h_i^2+2h_j^2+
                \csc^2\delta_{ij}(v_j-v_i)^2 .
\]
As $(f_p(D))'=-D^p(\log D)'$, it follows that
\begin{equation}\label{hessian}
 \ddot\Psi_p=2\sum_i d_i h_i^2+
   \sum_{i<j}W_{ij}\bigl[\csc^2\delta_{ij}(v_j-v_i)^2
                                      -p\ell_{ij}^2\bigr].
\end{equation}
For $p\le0$ this is positive for every nonzero tangent vector, since $v_1=0$. Also $D_{ij}\le\sqrt{u_i u_j}\le1$. At the boundary some $D_{ij}$ tends to zero, by loss of a row length or by a collision of directions modulo $\pi$. Thus $\Psi_p$ tends to $+\infty$.
\end{proof}

\subsection*{Why critical frames have orthonormal columns}

For any matrix $Z$ with all ordered minors positive, let
\[
          \Phi_p(Z)=\sum_{i<j}a_{ij} f_p(D_{ij}/\sqrt S).
\]
Right multiplication by a matrix of positive determinant leaves $\Phi_p$ unchanged. One representative has $Z^TZ=\mathrm{Id}_2$, by multiplication by $(Z^TZ)^{-1/2}$. Rotate its first row to the positive horizontal axis. All other rows lie in the upper half-plane and are in the order \eqref{domain}, by positivity of the minors. This representative is unique since two such orthonormal frames differ by a rotation fixing the first direction.

\begin{lemma}\label{iso}
Critical points of $\Phi_p$ modulo changes of basis of positive determinant correspond bijectively to critical points of $\Psi_p$ on \eqref{domain}. The latter satisfy $Z^TZ=\mathrm{Id}_2$.
\end{lemma}
\begin{proof}
First suppose $\Psi_p$ is critical. For any traceless symmetric two-by-two matrix $B$ use $Z\exp(sB)$, rescale to squared norm $\tr(Z^TZ)=2$, and rotate to restore the first direction. Before rescaling, every minor is unchanged. After rescaling, each minor is multiplied by
\[
          2/\tr\bigl(\exp(sB)Z^TZ\exp(sB)\bigr).
\]
Its logarithmic derivative is $-\tr(BZ^TZ)$ at zero. Thus $0=\dot\Psi_p=(\sum_{i<j}W_{ij})\tr(BZ^TZ)$, forcing $Z^TZ=\mathrm{Id}_2$ by the trace condition. At an orthonormal frame, $\dot S=2\tr(Z^T\dot Z)=0$ on the trace slice. Thus $d\Psi_p=d\Phi_p$ there. Rotation and scaling supply the two directions missing from the slice, and $\Phi_p$ is invariant in both. This proves both implications.
\end{proof}

\section{The radial equations}\label{sec:lift}

The identity $MI=\sum_{i<j}m_i m_j r_{ij}^2$ suggests using the scale-free quantities
\[
 \sigma_{ij}=\sqrt{m_i m_j}\,r_{ij}/\sqrt{MI},\qquad
 \mathcal F_p(q)=\sum_{i<j} a_{ij} f_p(\sigma_{ij}).
\]
Write $V=\sum_{i<j}b_{ij}r_{ij}^p$. Direct differentiation, including $p=0$, gives
\[
 d\mathcal F_p=(MI)^{-p/2}
 \left(-\sum_{i<j} b_{ij}r_{ij}^{p-1}\,dr_{ij}
                     +\frac{V}{2I}\,dI\right).
\]
The critical points under arbitrary planar variations are precisely the solutions of \eqref{cc}. In fact $dI=2\sum_i m_i(q_i-c)\cdot dq_i$ and the multiplier must be $V/I$ by taking scalar products in \eqref{cc}.

\begin{lemma}\label{lift}
Put a cocircular configuration on the unit circle centred at zero. Choose $q_i=(\cos 2t_i,\sin 2t_i)$ in the prescribed order and let $Y_i=\sqrt{m_i}(\cos t_i,\sin t_i)$. Then $q$ satisfies \eqref{cc} if and only if $Y$ is critical for $\Phi_p$.
\end{lemma}
\begin{proof}
The minors of $Y$ are $\sqrt{m_i m_j}\,r_{ij}/2$. The normalized minors are therefore exactly $\sigma_{ij}$. Let $J$ denote a positive quarter turn. At this configuration compare
\[
 \dot Y_i=h_iY_i+v_i JY_i,\qquad
 \dot q_i=2h_i q_i+2v_i Jq_i ,
\]
where $J$ acts on each planar vector. For angular changes the equality of the relative derivatives of minors and distances follows from $r_{ij}=2\sin(t_j-t_i)$. For radial changes,
\[
 \frac{\dot r_{ij}}{r_{ij}}
 =\frac{(q_i-q_j)\cdot(2h_iq_i-2h_jq_j)}{r_{ij}^2}
 = h_i+h_j
 =\frac{\dot D_{ij}}{D_{ij}},
\]
because $(q_i-q_j)\cdot q_i=(q_j-q_i)\cdot q_j=r_{ij}^2/2$. These equalities pass to the normalized lists by differentiation of their Euclidean norms. Thus the two differentials agree for the paired variations. Each list of variations spans its entire ambient tangent space, proving equivalence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} for $\rho\ge2$]
Every cocircular solution gives the same normalized matrix by Lemmas~\ref{convex}--\ref{lift}. Its minors determine every $\sigma_{ij}$, hence all the distances up to one positive factor. These determine the shape up to reflection. Indeed after centring, the squared distances determine the Gram matrix by polarization. The specified circular order distinguishes the orientations.
\end{proof}

\section{Powers below two}\label{powers}
We prove the extension stated in Theorem~\ref{main}. The key point is that \eqref{hessian} suffices at a critical point, where the weights and row lengths are related.

\begin{lemma}\label{critpowers}
For $0\le p\le1/2$ and arbitrary $a_{ij}>0$ there is exactly one critical point of $\Psi_p$ in \eqref{domain}. Its Hessian is positive definite there. The same holds for $0\le p\le2/3$ if $a_{ij}=a_i a_j$ with $a_i>0$.
\end{lemma}
\begin{proof}
For $p=0$ use Lemma~\ref{convex}. Assume $p>0$ and write $Q=\sum_{i<j}W_{ij}$. The first variation in the lengths and angles at a critical point gives
\begin{equation}\label{crit}
 d_i=Q u_i,\qquad \sum_{j\ne i}W_{ij}\cot(t_j-t_i)=0.
\end{equation}
Indeed $\sum_i d_i h_i=0$ whenever $\sum_i u_i h_i=0$, and $\sum_i d_i=2Q$. The omitted angular equation follows by rotation invariance. For a tangent vector as in \eqref{hessian} put
\[
 H^2=\sum_i d_i h_i^2,\quad
 B^2=\sum_{i<j}W_{ij}\cot^2\delta_{ij}(v_j-v_i)^2,\quad
 R=\sum_{i<j}W_{ij}(v_j-v_i)^2 ,
\]
where $H,B$ are nonnegative. Always $\sum_{i<j} W_{ij}(h_i+h_j)^2\le2H^2$. We show that for factored coefficients the right side can be replaced by $H^2$.

Suppose $0<p\le2/3$ and put $P_i=(\cos 2t_i,\sin 2t_i)$. Then
\[
 W_{ij}=2^{-p}(a_i u_i^{p/2})(a_j u_j^{p/2})|P_i-P_j|^p.
\]
The distance power matrix has at most one positive eigenvalue. We include the negative type argument following the ideas of Schoenberg~\cite{Sch38}. For $0<p<2$,
\[
 r^p=c_p\int_0^\infty(1-e^{-\tau r^2})\tau^{-1-p/2}\,d\tau,
\]
with $c_p>0$ obtained by taking $r=1$. The Gaussian matrix $(e^{-\tau|P_i-P_j|^2})_{ij}$ is positive semidefinite. Expand $e^{2\tau P_i\cdot P_j}$ in powers of the inner product, each a Gram matrix of tensor powers, and multiply rows and columns by $e^{-\tau|P_i|^2}$. The integral therefore gives a nonpositive form on the hyperplane of coordinate sum zero. The inertia is unchanged under positive diagonal congruence.

It follows that $W$ has at most one positive eigenvalue. As $\mathbf1^TW\mathbf1=2Q>0$ and $\mathbf1^TWh=\sum_i d_i h_i=Q\sum_i u_i h_i=0$, we get $h^TWh\le0$. Thus $\sum_{i<j}W_{ij}(h_i+h_j)^2=H^2+h^TWh\le H^2$.

Take $\gamma=2$ in the arbitrary case, $\gamma=1$ in the factored case for $p>0$. The triangle inequality for the weighted Euclidean norm gives $\sum_{i<j}W_{ij}\ell_{ij}^2\le(\sqrt{\gamma}H+B)^2$. Equation \eqref{hessian} implies
\[
 \ddot\Psi_p\ge R+(2-\gamma p)H^2-2p\sqrt\gamma HB+(1-p)B^2.
\]
The determinant of the last quadratic form is $2-(2+\gamma)p$, nonnegative in the stated ranges. Even at the two endpoints the right side is positive for every nonzero variation. Indeed if $R=0$, then $v=0$, $B=0$ and the coefficient of $H^2$ is positive.

It remains to count critical points. Keep the coefficients $a_{ij}$ fixed and vary $p$ from zero to the specified value. By Lemma~\ref{iso}, at a critical point $\sum_{j\ne i}D_{ij}^2=u_i$ where we use $D_{ji}=D_{ij}$ in sums. This follows by taking the squared norm of the vector of determinants with the $i$th row, using $Z^TZ=\mathrm{Id}_2$. Hence
\[
 Q u_i=d_i\ge\min_{k<l}a_{kl}\,(u_i/(N-1))^{1/3},
       \qquad Q\le\sum_{k<l}a_{kl},
\]
since some minor is at least $\sqrt{u_i/(N-1)}$, every minor is at most one, and $p\le2/3$. The $u_i$ stay bounded away from zero.

If any directions coalesce modulo $\pi$, pass to a limiting list of directions and choose representatives in an interval of length $\pi$ whose endpoints avoid the list. This does not change the cotangents or the absolute values of the minors. Take the first angle of a coalescing group, passing to a subsequence if needed. In its angular equation each other member of the group contributes a positive term bounded below by a positive constant times $(t_j-t_i)^{-1/3}$, while the terms from outside are bounded. This is impossible. Thus the critical set over the parameter interval is compact and lies in the open domain. By the implicit function theorem each critical point continues uniquely near its parameter. Compactness excludes additional points approaching from outside these neighbourhoods. The finite number of critical points is therefore locally constant, with one-sided neighbourhoods at the endpoints, and equals one by Lemma~\ref{convex}.
\end{proof}

At the prescribed exponent the relation $b_{ij}=b_i b_j$ gives $a_{ij}=(b_i m_i^{-p/2})(b_j m_j^{-p/2})$. The continuation keeps these $a_{ij}$ fixed. It need not keep the physical $b_{ij}$ fixed as $p$ varies. The lifting argument completes the proof of Theorem~\ref{main}.

\section{Which masses admit a solution?}\label{test}

\begin{theorem}\label{metric}
Let $Z$ be the unique critical frame from \eqref{domain}--\eqref{objective} in the ranges of Theorem~\ref{main}. There is a cocircular solution in the prescribed order if and only if a positive definite real symmetric two-by-two matrix $G$ satisfies
\begin{equation}\label{metric-eq}
                      Z_i G Z_i^T=m_i\quad(1\le i\le N).
\end{equation}
The first three equations determine $G$ uniquely. Thus there are $N-3$ scalar equalities to check in addition to positivity.
\end{theorem}
\begin{proof}
If a physical lift $Y$ exists, the previous lemmas give $Y=ZB$ with $\det B>0$, so take $G=BB^T$. Conversely let $Y=ZG^{1/2}$. Its rows have the prescribed lengths and all its ordered minors are positive. After a rotation putting the first row on the positive horizontal axis, doubling the angles gives distinct points in the required order. By invariance $Y$ is critical for $\Phi_p$, so Lemma~\ref{lift} applies. A quadratic form vanishing on three distinct lines in the plane is zero. The first three rows give such lines and hence three independent equations on the three entries of $G$.
\end{proof}

For example, take $b_{ij}=m_i m_j$, four equal masses and the order $1,2,3,4$. The regular square gives $u_i=1/2$, $t_i=(i-1)\pi/4$ and $G=2m_1\mathrm{Id}_2$.

For general coefficients the positivity check is essential. Let $N=3$, $m_i=1$, $\rho=2$ and $(b_{12},b_{13},b_{23})=(9,1,1)$. The three row equations have a unique symmetric solution and there are no residual equalities. Any physical triangle would have $b_{ij}r_{ij}^{-2}=\lambda/3$ by independence of its two edge vectors at each vertex. The required side ratio $3:1:1$ violates the triangle inequality. These coefficients even factor as the pair products of $3,3,1/3$.

\begin{corollary}\label{analytic}
For fixed $\rho$ in the ranges of Theorem~\ref{main} and a fixed cyclic order, the mass and coefficient data admitting a solution are described by real analytic equalities and strict inequalities on the positive parameter domain. For rational $\rho$ this description is also semialgebraic. No independence of the tests is asserted.
\end{corollary}
\begin{proof}
The invertible Hessian of $\Psi_p$ gives a locally analytic critical frame by the implicit function theorem. Uniqueness makes the local frames agree. Solve \eqref{metric-eq} at the first three indices and test the remaining equations together with $G_{11}>0$ and $\det G>0$. For rational exponents one can instead write the critical equations in the entries of $Z$. The first derivative of $f_p$ is $-x^{p-1}$, even for the logarithmic case. After adjoining positive roots the equations are semialgebraic. The trace and rotation constraints are algebraic, and the condition of stationarity may be expressed with Lagrange multipliers. Projection gives the assertion.
\end{proof}

\section{The equations for the masses}\label{masslocus}

For the usual force law the positivity condition in Theorem~\ref{metric} follows from the equalities. This gives an explicit description of the mass locus using only analytic equations.

\begin{lemma}\label{differences}
Let $x_1<\cdots<x_N$, $r_{ij}=f(|x_i-x_j|)$ for a positive strictly increasing function on the range of separations, and $\rho>0$. Define
\[
 (Av)_i=\sum_{j\ne i}m_j r_{ij}^{-\rho}(v_i-v_j).
\]
If an eigenspace of $A$ for a nonzero eigenvalue contains a strictly increasing vector, it is one-dimensional.
\end{lemma}
\begin{proof}
Put $(Dv)_i=v_{i+1}-v_i$. As $A$ kills constants, $DA=LD$ for a unique matrix $L$. Testing the step vectors $v_j=\mathbf{1}_{j>k}$ gives, for $k\ne i$,
\[
 L_{ik}=
 \begin{cases}
 \sum_{j\le k}m_j(r_{i+1,j}^{-\rho}-r_{ij}^{-\rho}),&k<i,\\
 \sum_{j>k}m_j(r_{ij}^{-\rho}-r_{i+1,j}^{-\rho}),&k>i .
 \end{cases}
\]
Each coefficient displayed is strictly negative. Let $g$ be a strictly increasing eigenvector and $f_0$ another eigenvector for the same eigenvalue. Set
\[
 \gamma=\max_i (Df_0)_i/(Dg)_i,\qquad w=\gamma Dg-Df_0 .
\]
Then $w\ge0$ has a zero entry and $Lw$ equals the eigenvalue times $w$. The corresponding row forces every entry to vanish. Thus $f_0-\gamma g$ is constant, and it is zero since the eigenvalue is nonzero.
\end{proof}

\begin{theorem}\label{automatic}
Let $b_{ij}=m_i m_j$ and $\rho\ge4/3$. If a real symmetric $G$ satisfies all of \eqref{metric-eq}, then $G$ is positive definite. Thus a given order admits a cocircular solution precisely when the $N-3$ residuals obtained by solving the first three equations vanish.
\end{theorem}

\begin{proof}
A negative semidefinite form is impossible since all $m_i>0$. If $G$ is indefinite or of rank one, write $G=B J B^T$ with $\det B>0$ and $J=\operatorname{diag}(1,-1)$ or $\operatorname{diag}(1,0)$, respectively. The rows of $ZB$ then have the form $\varepsilon_i\sqrt{m_i}\,Y_i$, with $\varepsilon_i=\pm1$ and
\[
 \begin{array}{lll}
 \text{indefinite:}& Y_i=(\cosh x_i,\sinh x_i),&
       r_{ij}=|\det(Y_i,Y_j)|=|\sinh(x_i-x_j)|,\\
 \text{rank one:}&Y_i=(1,x_i),&
       r_{ij}=|\det(Y_i,Y_j)|=|x_i-x_j|.
 \end{array}
\]
Here $r_{ij}$ are auxiliary numbers. The $x_i$ are distinct because all minors are nonzero. Use the original signs on the rows when taking variations. Absolute determinants have the same logarithmic derivatives as the positive signed representatives.

Put $\Delta=x_i-x_j$ and define
\[
  \kappa=\frac{\sum_{i<j}m_i m_j r_{ij}^{2-\rho}}
                {\sum_{i<j}m_i m_j r_{ij}^2},\qquad
  K_{ij}=r_{ij}^{-\rho}-\kappa .
\]
Stationarity of $\Phi_p$ at $ZB$ means $\sum_{i<j}m_i m_j K_{ij}r_{ij}^2\,d\log r_{ij}=0$ for variations of the rows, by differentiating the normalized minors. First multiply row $i$ by a scalar near one, then vary $x_i$ alone. These tests give
\begin{equation}\label{hyperbolic}
 \sum_{j\ne i}m_j K_{ij}r_{ij}^2=0,\qquad
 \sum_{j\ne i}m_j K_{ij}
 \begin{cases}
  \sinh\Delta\cosh\Delta,&\text{indefinite},\\
  \Delta,&\text{rank one}
 \end{cases}=0 .
\end{equation}
Define $(Av)_i=\sum_{j\ne i}m_j r_{ij}^{-\rho}(v_i-v_j)$. In the indefinite case let $f_i=\cosh(2x_i)$ and $g_i=\sinh(2x_i)$. The identity
\[
 f_i-f_j=-2f_i\sinh^2\Delta+2g_i\sinh\Delta\cosh\Delta
\]
and its counterpart interchanging $f,g$ show that both $\sum_j m_j K_{ij}(f_i-f_j)$ and its analogue for $g$ vanish, with $j=i$ omitted. For rank one use $f_i=x_i^2$, $g_i=x_i$ and $x_i^2-x_j^2=2x_i\Delta-\Delta^2$. Thus, after subtracting their mass means, $f,g$ are eigenvectors of $A$ for the same positive eigenvalue $M\kappa$. They are independent, since no line meets the indicated hyperbola or parabola in three distinct points.

Order the rows by increasing $x_i$. Both $|\sinh(x_i-x_j)|$ and $|x_i-x_j|$ are strictly increasing functions of the separation, and subtracting the mean preserves strict increase of $g$. Lemma~\ref{differences} contradicts independence.
\end{proof}

\begin{corollary}\label{proper}
For the usual law with $\rho\ge4/3$ and $N\ge4$, the masses admitting a cocircular configuration form a proper real analytic subset of the positive orthant. For rational $\rho$ their real Zariski closure is proper. In particular these conclusions hold for both the Newtonian and the logarithmic problem.
\end{corollary}
\begin{proof}
For each order take the sum of the squares of the $N-3$ residuals in Theorem~\ref{automatic}, and take the product over orders. This real analytic function vanishes precisely on the stated set. We exhibit masses for which no order works.

Take $n=N-1$ unit masses and one mass tending to zero. Suppose there are cocircular solutions along a sequence. Normalize $\lambda=1$, $c=0$. All positions are bounded. Otherwise divide them by the largest norm $R$ and take a convergent subsequence. For a group of labels sharing a limit of norm one, sum the equations over the group and divide by its total mass and by $R$. Internal forces cancel. The crossing terms are $O(R^{-\rho})$, whereas the mean normalized position has norm tending to one.

If the smallest pair distance $\delta$ tends to zero, pass to a subsequence with the same closest pair. Subtract one endpoint and divide the positions by $\delta$. Take the entire group staying bounded in this scale, passing to a subsequence so the other labels recede to infinity. The group has at least two distinct limiting points and at least one unit mass. Divide each equation by $m_i$ and multiply by $\delta^{\rho-1}$. The right sides tend to zero, as do the exterior forces since $\rho>1$. If at least two unit masses are present in the group, the limiting unit masses have zero internal force at every vertex. Pairing with their positions and summing gives a strictly positive sum of powers of distances, a contradiction. If there is just one unit mass, the light body is acted on by that single mass, again impossible. Thus no collision occurs.

The limiting unit masses are therefore central. We check that the circles cannot flatten as the mass tends to zero.

In fact no cocircular solution for $b_{ij}=m_i m_j$ in this range lies in a closed semicircle. For the four-body antecedent see~\cite[Lemma~1(a)]{ASV13}. If the points lay in such a semicircle, we could take their angular coordinates as the ordered $x_i$ and project onto the tangent direction at its midpoint. The projected coordinate would be strictly increasing, including at the endpoints. Chords strictly increase with angular separation up to $\pi$. The two coordinate columns with their mass means subtracted would be independent eigenvectors of $A$ for the same positive eigenvalue by \eqref{cc}, contradicting Lemma~\ref{differences}. Hence the circumcentre lies in the interior of the convex hull. The circumcentres and radii stay bounded, and the $n\ge3$ limiting unit masses lie on a genuine circle.

They form a regular $n$-gon by Theorem~\ref{main}, since such a polygon exists for each order. Rescale their circle to radius one. The limiting light body must satisfy the same equation after division by its mass, with the same multiplier. Project radially and put $p=2-\rho$. The value of $\sum_{j=1}^n|q-q_j|^p$ at the light body must equal the corresponding sum at a vertex with its self term deleted. For $p=0$ this requires $n=n-1$. For $p<0$ the sum on a gap is minimized at its midpoint, by symmetry and the strict convexity of $(2\sin(t/2))^p$ on $(0,2\pi)$. At the midpoint the angular distances in units of one gap are $1/2,1/2,3/2,3/2,\ldots$, up to a possible final antipode. At a vertex they are $1,1,2,2,\ldots$, with the same convention. The first $n-1$ midpoint distances are strictly shorter term by term, and the midpoint sum has one additional positive term. For $0<p\le2/3$, each summand $(2\sin(t/2))^p$ is strictly concave between vertices. The sum has the same value at the two endpoints of a gap, the self term being zero there. It is strictly greater throughout the gap. This proves impossibility in every case.

The zero set of a nonzero real analytic function on a connected open set has empty interior. For rational $\rho$ the set is also semialgebraic by Corollary~\ref{analytic}, so its real Zariski closure has dimension less than $N$ by~\cite[Proposition~2.8.2 and Corollary~2.8.9]{BCR98}.
\end{proof}

For four Newtonian bodies Cors and Roberts~\cite[p.~365, remark (5)]{CR12} found containment in a two-dimensional algebraic variety after normalizing one of the masses. Corollary~\ref{proper} gives properness for every $N\ge4$ in the stated ranges. It gives no exact codimension or independence of the $N-3$ residuals.

\subsection{Two restrictions on the masses}

\begin{corollary}\label{vortex-example}
For $N\ge4$ like-signed vortices with $N-1$ equal strengths and one different strength, no cocircular relative equilibrium exists.
\end{corollary}
\begin{proof}
Use the unit circle and put $b_{ij}=m_i m_j$, $\rho=2$. Taking the scalar product with $q_i$ in each equation gives
\[
                    M-m_i=2\lambda(1-c\cdot q_i).
\]
The positions of three equal strengths have the same projection on $c$. A line meets a circle in at most two points, so $c=0$. The equations then force all strengths equal.
\end{proof}

\begin{corollary}\label{alternating}
In the usual law with $\rho\ge4/3$ an even number $2k\ge4$ of masses in alternating order $a,b,a,b,\ldots$ can form a cocircular central configuration only if $a=b$.
\end{corollary}
\begin{proof}
Reflect the circle and reverse the order of the labels around any one vertex, keeping that vertex fixed. The masses agree under this reversal. This simultaneous reflection and relabelling preserves the specified order. By uniqueness the two incident angular gaps at that vertex agree. Doing this at every vertex gives a regular polygon. For $\rho\ge2$, equality of the masses on a regular polygon with $N\ge4$ also follows from Wang~\cite[Theorem~1]{Wan19}. The following comparison includes $4/3\le\rho<2$. The mass centre is the circumcentre, since each parity class forms a regular $k$-gon, or a diameter for $k=2$. At consecutive vertices the difference of the radial equations is proportional to
\[
 (a-b)\left(\sum_{j=1}^{k-1}(2\sin(\pi j/k))^p
 -\sum_{j=0}^{k-1}(2\sin(\pi(j+1/2)/k))^p\right),\qquad p=2-\rho .
\]
The second sum is larger. For $p=0$ the sums count $k-1$ and $k$ terms. For $p<0$, match the midpoint distances in increasing order with the vertex distances, which are longer, and retain the additional midpoint term. For $0<p\le2/3$ use strict concavity of $(2\sin(t/2))^p$ between the endpoints of the interval $[0,2\pi]$ and the midpoint inequality on each of its $k$ equal subintervals. Thus $a=b$.
\end{proof}

\section{Angular rigidity and nearby circles}\label{near}

On a circle the determinant identity of Lemma~\ref{lift} holds along the whole angular variation. The radial derivatives agree only to first order. We therefore restrict the Hessian to the angular variables.

\begin{theorem}\label{angular}
Under the hypotheses of Theorem~\ref{main}, normalize the circumcircle to the unit circle about the origin and fix the first angle. At a cocircular solution the angular Hessian of $\mathcal F_p$ is positive definite. In this normalization the solution is isolated in the local complexification of the circular equations on the branches through the positive real distances.
\end{theorem}
\begin{proof}
On the physical circle $\mathcal F_p$ equals $\Psi_p$ evaluated at the orthonormal representative of $Y$ with its first row pinned. This is a real analytic map of the angles. Its differential is injective modulo common rotation. Indeed, if the representative has zero variation, differentiating the change of basis gives $\dot Y=YB$ for a single two-by-two matrix $B$. The fixed lengths of the rows imply $Y_i(B+B^T)Y_i^T=0$ for all $i$. Three distinct directions force $B+B^T=0$, so all angles have the same velocity. The fixed first angle makes this velocity zero.

The first derivative of $\Psi_p$ on the trace slice is zero at the representative. Hence the restricted Hessian is the pullback of its positive definite Hessian by this injective differential. To complexify locally, use the bilinear extension of the squared distances and choose the logarithm near each positive real value to define all powers. Since $I\ne0$, eliminate $\lambda=V/I$ on these branches. The pinned angular gradient has invertible derivative, so the holomorphic inverse function theorem makes its zero isolated. The full circular equations imply these angular equations by the differential of $\mathcal F_p$ on the same branches.
\end{proof}

Here is one consequence for configurations which need not be circular. The centre in this statement is an auxiliary marked point. No mass is put there.

\begin{theorem}\label{tube}
Fix $N$, positive masses and an order. Put $b_{ij}=m_i m_j$ and fix $\rho\ge4/3$ and $\eta>0$. There is an $\epsilon>0$ such that, for each prescribed list $1\le R_i\le1+\epsilon$, there is at most one solution up to rotation of
\[
  \eqref{cc},\qquad |q_i|=R_i,\qquad
                 \max_{i,j}r_{ij}\ge\eta ,
\]
with distinct directions in the given order about the origin. The conclusion holds in particular with the diameter condition replaced by the requirement that the origin lie in the convex hull. If the given circular order admits no cocircular solution, the corresponding nearby lists admit none under the same diameter condition.
\end{theorem}
\begin{proof}
Consider a sequence with all $R_i\to1$, pinning $q_1$ to the positive horizontal axis. Pass to a convergent subsequence. The limiting list has at least two distinct sites. Choose a site different from the limiting centre of mass. Sum \eqref{cc} over all its labels. Internal terms cancel and crossing forces are bounded. The vector multiplying $\lambda$ has nonzero limit, so the multipliers remain bounded.

A collision at any site is now impossible. If $A$ comprises all labels converging to that site, let $a$ be their current mass centre and $\delta$ their diameter. Take scalar products of \eqref{cc} with $q_i-a$ and sum on $A$. The right side and the exterior terms are $O(\delta)$. The internal sum $\sum_{i<j,\ i,j\in A}m_i m_j r_{ij}^{2-\rho}$ is bounded below by a positive constant times $\delta^{2-\rho}$, using the pair at the diameter. Since $\rho>1$, this contradicts $\delta\to0$.

Thus every such sequence has a subsequence tending to a physical unit-circle solution in the specified order. There is at most one such limit by Theorem~\ref{main}. Write $q_i=R_i(\cos\theta_i,\sin\theta_i)$, with $\theta_1=0$. Theorem~\ref{angular} and the implicit function theorem give a unique local solution of the angular critical equations for each nearby list of radii. All full solutions satisfy those equations. Two solutions for each of a sequence of lists tending to the unit list would both enter this same neighbourhood, a contradiction. Finally the distance of any vertex from a point in the convex hull is at most the diameter, so one may use $\eta=1$ in that case.
\end{proof}

\subsection*{Limits of the argument}
Theorem~\ref{tube} fixes the ratios of the radii after a common choice of scale. The radii may vary along a family of unrestricted central configurations. Indeed the angular equations near a circular solution determine the angles as analytic functions of those radii. One must still impose the radial equations on the resulting functions. Angular positivity gives no corresponding positivity in all the radial directions. The general finiteness question of Smale~\cite[Problem~6]{Sma98} remains beyond this argument.

\section*{Acknowledgements}
\begin{sloppypar}
The first named author is partially supported by the National Key Research and Development Program of China (NKPs) [Grant Number 2024YFA1013201], the Natural Science Foundation of Chongqing (NSFCQ) [Grant Number \mbox{CSTB2024NSCQ-LZX0040}], and the Special Project of Chongqing Municipal Science and Technology Bureau [Grant Number 2025CCZ015].

\par\bigskip
\noindent\textbf{Declaration of AI use}\par\nobreak\smallskip

This manuscript was prepared and revised with the assistance of OpenAI's Codex, including help with proof analysis, mathematical exposition, notation, reference checking, and typesetting. The authors take full responsibility for the content.
\end{sloppypar}

\clearpage
\urlstyle{same}

\end{document}